\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1.02in,top=.98in,bottom=.95in,headheight=16pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{xcolor,fancyhdr}
\usepackage[unicode,colorlinks=true,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{162F42}
\definecolor{green}{HTML}{00625A}
\definecolor{slate}{HTML}{495F70}
\hypersetup{urlcolor=green,linkcolor=green,citecolor=green,
pdftitle={Counterexamples to Tretkoff's Expectation 3 in every dimension at least three},
pdfauthor={Christopher D. Long},
pdfsubject={Calabi-Yau varieties, complex multiplication and Hodge filtrations}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Fix}{\operatorname{Fix}}
\numberwithin{equation}{section}
\title{\bfseries\color{ink}Counterexamples to Tretkoff's Expectation 3\\in every dimension at least three}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We disprove Tretkoff's Expectation 3. For each $n\ge3$ we construct infinitely many pairwise nonisomorphic Calabi--Yau $n$-folds over $\Qbar$ with algebraic normalized periods of the volume form and non-CM primitive middle cohomology. In each dimension we give an example over $\Q$ using a CM Inose K3 surface. A base involution fixes an elliptic curve with $j$-invariant $125000/49$. Its first cohomology contributes to the resolution of a Borcea--Voisin quotient. For every polarization the step $F^{n-1}$ already generates the field of the full primitive Hodge flag, of transcendence degree one over $\Qbar$. The proof uses only classical results.
\end{abstract}

\section{The top line and the primitive flag}

Let $k=\Qbar\subset\C$. We write $H^j(X)$ for rational Betti cohomology. A Calabi--Yau $n$-fold here is smooth, connected and projective, with trivial canonical bundle and $h^{i,0}=0$ for $0<i<n$. For a rational ample class $L$ set
\[
 P=\ker\big(L\cup-:H^n(X)\longrightarrow H^{n+2}(X)\big).
\]
The top line $H^{n,0}(X)$ lies in $P_\C$. Write $T(X)$ for the smallest rational Hodge substructure whose complexification contains this line. For a complex subspace $U$ of a complexified rational space, $k(U)$ denotes the field generated over $k$ by ratios of its Pl\"ucker coordinates in a rational basis. Write $k(F^\bullet P)$ for the compositum of the fields $k(F^pP)$ of the filtration steps of $P_\C$.

Tretkoff's Expectation 3 \cite[\S6, p.~42]{Tr} asks whether $k(F^nP)=k$ for $X/k$ implies complex multiplication (CM) of $P$. The hypothesis says that the periods of a volume form divided by any one nonzero period are algebraic. Expectation 4 \cite[\S6, p.~43]{Tr} asks for CM of $T(X)$ under the same hypothesis. In dimensions one and two the complement of $T(X)$ in $P$ is zero or of type $(1,1)$. Both implications hold there by Schneider \cite{Sch}, in the form recalled in \cite[\S1]{Tr}, and by Tretkoff \cite{K3}.

\begin{theorem}\label{main}
For each $n\ge3$ there exist infinitely many pairwise nonisomorphic Calabi--Yau $n$-folds $X/k$ with $T(X)$ CM and $P$ non-CM for every polarization. For each $X$ there is an elliptic curve $C/k$ with period ratio $\tau_C$ such that
\[
 k(F^nP)=k,\qquad
 k(F^{n-1}P)=k(F^\bullet P)=k(\tau_C),\qquad
 \operatorname{trdeg}_k k(\tau_C)=1 .
\]
In every dimension one can take $X/\Q$ with $j(C)=125000/49$. For the threefold over $\Q$ the top line has field of definition $\Q(\sqrt{-2})$ over $\Q$, and $\dim T(X)=2$.
\end{theorem}

\newpage
A polarizable rational Hodge structure has CM if its Mumford--Tate group is a torus. This agrees with \cite[\S3, Definition 4]{Tr}. Indeed, if the real points of the Hodge group preserve the filtration, they preserve its conjugate and hence each Hodge summand. These points are Zariski dense, so the Hodge circle is central. Thus the Hodge group is commutative by minimality. Adjoining weight scalars preserves commutativity, and the Mumford--Tate group is connected and reductive. Conversely, a torus preserves the Hodge summands and splits over $k$, so all filtration steps are defined over $k$.

Okada and Watari \cite[Example 4.11]{OW} ask whether an involution on a CM K3 surface can fix a curve with non-CM Jacobian. Our example answers this affirmatively. Tretkoff \cite[\S\S4, 6]{Tr} separates the top-line argument from the conditions on ramification loci. Goto, Livn\'e and Yui \cite[Theorem 4.6]{GLY} give a positive criterion for a specified list of K3 surfaces with involution. We exhibit a different pair. The threefold in Theorem~\ref{three} already disproves Expectation 3 without any transcendence theorem. Section~\ref{primitive} handles primitivity in higher dimensions.

\section{A fixed fibre of an Inose surface}

Let $E/k$ be an elliptic curve with $x=j(E)\ne0,1728$. Put $J=x/1728$ and $a^3=J$. Take the smooth minimal elliptic surface $S$ of
\begin{equation}\label{eq}
 Y^2=X^3-3a^2 X+s+s^{-1}-2(1-J).
\end{equation}
This is the Inose K3 of $E\times E$ \cite{In}. For the normalized equation see \cite[Definition 2.1 and Remark 2.2]{KU}. In particular there is a dominant rational map
\[
 E\times E\dashrightarrow \operatorname{Km}(E\times E)\dashrightarrow S .
\]
Indeed the replacement $s=t^2$ gives the Kummer fibration by \cite[Definition 2.3 and Remark 2.4]{KU}, over the algebraic closure. The formulas here concern the general construction in their \S2 and require no degree-three isogeny.

\begin{lemma}\label{fixed}
The involution $\iota:(X,Y,s)\mapsto(X,Y,s^{-1})$ negates $H^{2,0}(S)$. Its only positive-genus fixed curve is the fibre $C$ at $s=-1$, with
\begin{equation}\label{j}
 j(C)=\frac{x^2}{4(x-1728)} .
\end{equation}
If $E$ has CM by the field $K$, all cohomology of $S$ is CM and the smallest field of definition of its Betti top line over $\Q$ is $K$.
\end{lemma}

\begin{proof}
The birational involution extends on the smooth minimal K3. Its fixed points lie over $\pm1$. At $-1$ the fibre is
\[
 Y^2=X^3-3a^2 X+2(J-2).
\]
The short Weierstrass formula gives $j=1728J^2/(J^2-(J-2)^2)$, with denominator $4(J-1)\ne0$. This proves \eqref{j}. The involution fixes this smooth fibre pointwise and has normal eigenvalue $-1$, so negates the nowhere vanishing two-form. At $1$ the equation reads
\[
 Y^2=(X-a)^2(X+2a)+(s-1)^2/s.
\]
Since $a\ne0$, the cubic is nodal, and the surface has an ordinary double point at its node. Its resolution adds a rational conic, and the strict transform is rational. The fixed locus is smooth by local linearization and consists of curves because the determinant on the tangent space at every fixed point is $-1$.

Resolve the rational map from $E^2$ by point blowups. Pullback on $H^2$ is injective by the degree formula. The added classes are Tate and $H^*(E^2)$ is CM if $E$ is CM. The pullback identifies the top line with $H^{1,0}(E)^{\otimes 2}$. In a rational basis it has coordinates $(1,\tau,\tau,\tau^2)$ with $\Q(\tau)=K$. Rational linear injections preserve projective coordinate fields, by a rational left inverse.
\end{proof}

\begin{proposition}\label{num}
One may take $x=8000$ and $a=5/3$. More generally, for every imaginary quadratic field $K\ne\Q(i)$ in which $7$ is inert, the choice $E=\C/\mathcal O_K$ gives a non-CM $C$.
\end{proposition}

\begin{proof}
The curve $E:y^2=u^3+4u^2+2u$ has $j=8000$. Its quotient by $(0,0)$ has equation $v^2=w^3-8w^2+8w$, via $w=u+4+2/u$, $v=y(1-2/u^2)$. Scaling by $(w,v)=(b^2u,b^3y)$ with $b^2=-2$ identifies the latter with $E$. Composing the quotient with inverse scaling gives an endomorphism acting by $b$ on $du/y$, so $K=\Q(\sqrt{-2})$. Formula \eqref{j} gives $125000/49$, which is not an algebraic integer. Every CM invariant is integral \cite[Theorem 20.12]{Su}.

For the general choice, $x$ is integral and different from $0,1728$ (the field of $j=0$ splits at $7$). At a place above $7$ take good reduction after finite extension. For example choose $c_4^3=x$, $c_6^2=x-1728$ and use coefficients $-c_4/48,-c_6/864$, giving discriminant $1$. The reduction is supersingular. Indeed after enlarging the field of good reduction the CM action extends to the elliptic scheme by the N\'eron mapping property. In ordinary reduction the geometric $7$-torsion would be cyclic of order seven \cite[V, Theorem 3.1(b)]{Si}, giving a unital map $\mathcal O_K/7\mathcal O_K\simeq\mathbb F_{49}\to\mathbb F_7$, impossible. For a reduced short equation $y^2=u^3+A u+B$ in characteristic seven, supersingularity forces the coefficient of $u^6$ in $(u^3+A u+B)^3$ to vanish \cite[V, Theorem 4.1(a)]{Si}. This coefficient is $3B$. Thus $B=0$ and $x\equiv1728$ at the place. This is a unit, so \eqref{j} has negative valuation there.
\end{proof}

\section{The quotient and the threefold over the rationals}

We recall the Borcea--Voisin construction \cite{Bo,Vo} in the form of \cite[\S4]{Tr}.

Let $S$ now be any projective K3 surface with an involution $\iota$ negating the two-form. Let $Y$ be a Calabi--Yau $m$-fold, $m\ge1$, with an involution $\rho$ negating the volume form and having smooth nonempty divisorial fixed locus $D$. Assume
\begin{equation}\label{inputs}
 H^*(Y),\,H^*(D)\text{ are CM in every degree},\qquad H^{m-1,0}(D)\ne0 .
\end{equation}
Work over $k$ and put $n=m+2$. For $m=1$ one can take any CM elliptic curve with negation, in which case $D$ consists of four points. Put $R=\Fix(\iota)$, $Z=R\times D$ and
\[
 X=\big(\operatorname{Bl}_{Z}(S\times Y)\big)/\langle\iota\times\rho\rangle .
\]
The empty centre is allowed.

\begin{lemma}\label{split}
The variety $X$ is Calabi--Yau and for each $j$ there is a rational Hodge isomorphism
\begin{equation}\label{bl}
 H^j(X)\simeq H^j(S\times Y)^{\iota\times\rho}
      \oplus H^{j-2}(R\times D)(-1).
\end{equation}
The top line comes from $H^{2,0}(S)\otimes H^{m,0}(Y)$.
\end{lemma}
\begin{proof}
The construction is projective. At any fixed point of $\iota$ the determinant on the tangent space is $-1$, so $R$ is a disjoint union of smooth curves if nonempty. Both normal variables $u,v$ at the centre change sign. In the chart $v=ut$ the quotient has coordinates $u^2,t$ along with those on the centre. The other chart is identical with $u,v$ interchanged. The invariant product volume descends without zeros since $du\wedge dv=\frac12 d(u^2)\wedge dt$. For the finite quotient, rational cohomology downstairs pulls back to the invariants. Indeed the finite map has no higher direct images of the constant sheaf and taking rational invariants is exact, with invariant direct image the constant sheaf. Pullback respects Hodge structures. In the blowup formula the involution acts trivially on the exceptional contribution since it fixes the centre and acts by a scalar on the normal bundle. This proves \eqref{bl}. The twist raises both indices by one, and the two factor volume forms separately are anti-invariant. Hence there are no intermediate holomorphic forms.
\end{proof}

\begin{theorem}\label{three}
Take the elliptic curve and the smooth minimal elliptic surface over $\Q$ given by
\[
 E:\ y^2=u^3+4u^2+2u,\qquad
 S:\ Y^2=X^3-\tfrac{25}{3}X+s+s^{-1}+\tfrac{196}{27}.
\]
Pair $s\mapsto 1/s$ with negation on $E$. The resulting Calabi--Yau threefold $X/\Q$ has $(h^{1,1},h^{2,1})=(20,14)$. Its top line has algebraic normalized periods and its primitive third cohomology is non-CM.
\end{theorem}

\begin{proof}
Here $a=5/3$ in \eqref{eq}. The smooth minimal elliptic model with section is defined over $\Q$ by uniqueness of the relatively minimal regular model. The involutions, their fixed subschemes, the blowup and the quotient are defined over $\Q$. The fixed fibre at $-1$ is
\[
 C:\quad Y^2=X^3-\tfrac{25}{3}X+\tfrac{142}{27}.
\]
At $1$ the nodal cubic has fixed strict transform. On the exceptional conic the tangent directions $[X-a:Y:s-1]$ transform by changing the sign of the last coordinate. Thus the conic is not pointwise fixed. This gives exactly one rational curve besides $C$.

In the quotient of the blowup, $H^1(X)=0$, hence $H^5(X)=0$ and $P=H^3(X)$. In particular
\[
 P\simeq \big(H^2(S)^-\otimes H^1(E)\big)
              \oplus H^1(C)(-1)^{\oplus4}.
\]
The superscript $-$ denotes the anti-invariant part for $\iota$. The four copies come from the four geometric points of $E[2]$, whether or not they are individually rational. The first summand is CM by Lemma~\ref{fixed} and contains the top line. In tensor coordinates that line is spanned by $(1,\tau)^{\otimes 3}$ up to a rational injection, with $\Q(\tau)=\Q(\sqrt{-2})$. Indeed we may pull back the $S$ factor as in Lemma~\ref{fixed}. The line and its conjugate are distinct and span a plane descending to $\Q$. This plane is a Hodge substructure and every rational Hodge substructure containing the line also contains its conjugate. Hence it is $T(X)$. By Proposition~\ref{num}, $j(C)=125000/49$ and $H^1(C)$ is non-CM. A Tate twist preserves the CM property in both directions, so the second summand prevents CM of $P$.

The fixed locus on $S$ has Euler number two. Write $r$ for the invariant rank in $H^2(S)$. Topological Lefschetz gives $2=2+r-(22-r)$, so the invariant and anti-invariant ranks are both $11$. Formula \eqref{bl} gives $h^{1,1}=11+1+8=20$ and $b_3=22+8=30$, hence $h^{2,1}=14$, in agreement with \cite[Proposition 4.1]{CG}.
\end{proof}

For an independent arithmetic check, scaling the coordinates of $C$ by $9$ and $27$ gives $y^2=u^3-675u+3834$. At the good primes $11,13$ the point counts including infinity are $8,18$. The traces $4,-4$ are prime to the respective characteristics, so these reductions are ordinary. Their geometric endomorphism algebras are imaginary quadratic \cite[V, Theorem 3.1(b)]{Si} and contain Frobenius. The Frobenius discriminants $-28,-36$ therefore identify the fields as $\Q(\sqrt{-7})$ and $\Q(i)$. A CM action would specialize after finite extension and embed its field into both, which is impossible.

\newpage
\section{What the primitive flag detects}\label{primitive}

We return to the general quotient of Lemma~\ref{split}. For CM structures we use closure under direct sums, tensor products, duals and subquotients. This follows because the joint Mumford--Tate group lies in a product of tori.

\begin{theorem}\label{criterion}
Under \eqref{inputs}, the top line of $X$ is algebraic in Betti coordinates if and only if $S$ is CM. For any polarization of $X$, $P$ is CM if and only if $S$ and the Jacobians of all components of $R$ are CM.
\end{theorem}
\begin{proof}
A CM Hodge structure has all Hodge summands defined over $k$, by splitting its torus there. The projective field of a pure tensor is the compositum of those of its factors, by taking coordinate ratios in a fixed nonzero slice. Thus the first equivalence follows from Lemma~\ref{split} and the K3 theorem \cite{K3}. If the stated CM conditions hold, \eqref{bl} gives CM in every degree.

Conversely, let $P$ be CM. Its top line is algebraic, so $S$ is CM. For a component $C$ of $R$ let $A=H^1(C)$, $B=H^{m-1}(D)$ and regard
\[
 W=(A\otimes B)(-1)\subset H^n(X)
\]
as a rational Hodge summand by \eqref{bl}. For every choice of $L$,
\begin{equation}\label{slice}
 F^{n-1}P_\C\cap W_\C
   = W^{n-1,1}=H^{1,0}(C)\otimes H^{m-1,0}(D)
\end{equation}
in the tensor coordinates, suppressing the Tate basis. Indeed $L$ takes $H^{n-1,1}$ into $H^{n,2}=0$ by duality with $H^{0,n-2}=0$, and $W^{n,0}=0$. We do not require that all exceptional classes be primitive.

Set $U=P\cap W$. The image of the evaluation morphism
\[
 U(1)\otimes B^\vee\longrightarrow A
\]
contains $H^{1,0}(C)$ after complexification by \eqref{slice} and the nonvanishing in \eqref{inputs}. By conjugation it contains $H^{0,1}(C)$ too. Thus $A$ is a quotient of a CM structure. This is the desired CM condition on the Jacobian.
\end{proof}

\begin{corollary}\label{field}
For the surfaces of Lemma~\ref{fixed} with $E$ CM, the fields satisfy
\[
 k(F^n P)=k,\qquad k(F^{n-1}P)=k(F^\bullet P)=k(\tau_C).
\]
Here $\tau_C$ is a ratio of lattice periods in any oriented basis of $C$.
\end{corollary}

\begin{proof}
The top-line assertion follows from Theorem~\ref{criterion}. Every Hodge filtration step of $H^n(X)$ is defined over $k(\tau_C)$ by \eqref{bl}. Indeed the only possibly non-CM terms come from $H^1(C)$, whose filtration is defined over this field. Tensor filtrations use sums of products of filtered steps, and passing to $P$ uses intersection with a rational subspace. Conversely \eqref{slice} is defined over $k(F^{n-1}P)$. Contracting by any rational functional on $B$ nonzero on $H^{m-1,0}(D)$ recovers $H^{1,0}(C)$. This proves the claim. For a non-CM $C/k$ Schneider's theorem \cite{Sch} gives $\tau_C\notin k$.
\end{proof}

\newpage
\section{Examples in every dimension}

For $m\ge2$ take the smooth connected double cover $Y\to\PP^m$ branched along the Fermat hypersurface $D$ given by $\sum_{i=0}^m z_i^{2m+2}=0$. Identify $D$ with the fixed divisor. The double cover canonical formula gives $K_Y\simeq\mathcal O_Y$ and the direct image of the structure sheaf is $\mathcal O\oplus\mathcal O(-m-1)$, giving the required vanishings. The involution negates the volume form by its normal action. By adjunction $K_D=\mathcal O_D(m+1)$, so $H^{m-1,0}(D)\ne0$. The Fermat hypersurface of degree $d=2m+2$ in $\PP^{m+1}$ maps finitely onto $Y$ by using the last coordinate to the power $m+1$ as the square-root coordinate for the negative of the displayed sum.

We include the classical character calculation for Fermat hypersurfaces. For the character decomposition in even dimension see also \cite[Theorem 2.1(a)]{DS}. On a Fermat hypersurface of dimension $r\ge1$ the diagonal group $\mu_d^{r+2}/\mu_d$ acts on primitive middle cohomology. Each character has multiplicity at most one. Indeed a character trivial on one coordinate subgroup cannot occur, since quotient by that subgroup is $\PP^r$ and the invariant middle cohomology is ambient. For a character nontrivial on every coordinate subgroup the coordinate boundary contributes nothing, by stratification according to the zero coordinates. On the complement the $d$th-power map is a torsor for the diagonal group over $\PP^r$ minus $r+2$ hyperplanes in general position. Its compactly supported Euler characteristic in each character equals that of the base, by lifting a finite cell decomposition. This is
\[
 \sum_{j=0}^{r}(-1)^j\binom{r+2}{j}(r-j+1)=(-1)^r.
\]
Only middle cohomology contributes by weak Lefschetz and duality. Thus the assertion follows. The Mumford--Tate group commutes with these rational cohomology operators, hence acts diagonally on the primitive part over $\C$. The other classes are Tate. This proves \eqref{inputs} for $D$ and, by finite pullback, for $Y$.

\begin{proof}[Proof of Theorem~\ref{main}]
Use Proposition~\ref{num} and the double cover above, taking $Y=E$ with negation for $m=1$. The CM product summand in \eqref{bl} contains the top line when $E$ is CM, so $T(X)$ is CM. Corollary~\ref{field} proves the field assertions. The nonalgebraic step rules out CM of $P$. The rational model of Theorem~\ref{three} works with the displayed double cover in place of the elliptic factor, since that cover and the deck involution are also defined over $\Q$.

For fixed $n$, vary $K$ through the fields of Proposition~\ref{num}. For example take $K=\Q(\sqrt{-p})$ for primes $p\equiv1\bmod 7$, an infinite set by Dirichlet's theorem. Then $-p$ is a nonsquare modulo seven. By Lemma~\ref{fixed} and the tensor formula, the smallest field over $\Q$ of the top line is $K$ for $m=1$. For $m\ge2$ it is $KF$, where $F$ is the field of the top line of the fixed double cover. The field $F$ is a number field since the top line has finitely many algebraic coordinate ratios. The projective field of the top line is an isomorphism invariant by rational functoriality. Each number field contains only finitely many quadratic subfields. Thus infinitely many different top fields, and hence infinitely many isomorphism classes, occur.
\end{proof}

\paragraph{Related work.}
An unpublished manuscript of the author \cite[\S\S2--4]{Long} uses fibrewise negation on an Inose surface and already gives the threefold separation implicitly. Here base inversion yields a smooth fixed fibre with the invariant \eqref{j}. The argument is independent of that manuscript.

\paragraph{AI disclosure.}
Christopher D. Long directed the project. OpenAI ChatGPT and Codex developed the argument, checked the calculations and generated most of the text.

\end{document}